\documentclass[11pt,a4paper]{article}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E59}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink]{hyperref}
\hypersetup{pdftitle={Bounded-Degree Real Root Selection in Analytic Orbit Realization},pdfauthor={Etsuo Kato}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{example}[theorem]{Example}
\newtheorem*{remark}{Remark}
\title{\vspace{-1.6em}\bfseries\Large Bounded-Degree Real Root Selection\\[3pt]in Analytic Orbit Realization}
\author{Etsuo Kato}
\date{\normalsize 2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We measure an algebraic operation by the degree of the polynomial from which an ordered real root may be selected. For a convergent analytic orbit with algebraic tail we extend the one-period criterion for real radicals to this model. A standard linear disjointness argument controls the degree at each step of descent. We bound the least degree $\rho$ from below using the simple sections of symmetric groups. When the successive normal-closure groups are eventually solvable, $\rho$ equals the eventual largest prime divisor of their orders, with value one for the trivial group. The finite values are exactly $1,2,3,5,6,7,\ldots$. Each is attained by a one-coordinate realization of a quadratically convergent orbit. We also give a criterion for real radicals restricted to prescribed primes.



\end{abstract}

\section{Two ways of restricting a root operation}\label{sec:model}

A real cube root is a particular real solution of a binomial. Selecting the second real root of an arbitrary cubic is a different operation. For instance the three-real-root cubic in \cite[Proposition~6.5]{radicals} permits a single cubic selection but precludes every finite realization by real radicals. This distinction motivates a degree scale which retains the order of the roots.

Write $\mathbb A$ for the field of real algebraic numbers. Let $T$ be a nonconstant real analytic germ fixing $\alpha$. Fix a sequence $x_n\to\alpha$, never reaching $\alpha$, with $x_{n+1}=T(x_n)$ and $x_n\in\mathbb A$ eventually. A realization has finitely many real coordinates, initial entries and constants in $\mathbb A$, and fixed formulas for update and output. Its output equals $x_n$ exactly from some index onward. No initialization algorithm from a single output is required.

An operation of bound $b\ge1$ selects the $j$th smallest distinct real root of a nonzero polynomial of degree at most $b$ in one variable with already computed coefficients. The rank is fixed in each instruction. All expressions must be defined on the tail. Field operations are free. Denote the minimum bound by $\rho$, allowing infinity. For $b=1$ this is rational realization. These operations are semialgebraic by real quantifier elimination. Accordingly \cite[Theorem~2.1]{dimension} requires finite
\[
m=\operatorname{trdeg}_{\mathbb A}\bigcup_n K_n,\qquad
K_n=\mathbb A(X_0,\ldots,X_n),\qquad X_j=T^{\circ j}(x).
\]
Here $X_j$ are germs. Except in Proposition~\ref{finite}, we assume $m<\infty$ from here on. Write $\sigma f=f\circ T$. Once $X_{n+1}$ is algebraic over $K_n$, the subsequent degrees are finite and nonincreasing, since
\[
K_{n+2}=K_{n+1}\,\sigma K_{n+1},\qquad
[K_{n+2}:K_{n+1}]\le [\sigma K_{n+1}:\sigma K_n]=[K_{n+1}:K_n].
\]
Let $d$ be the stable value of these positive integers. Choose $r\ge1$ so that all degrees from $K_r$ onward equal $d$, and put $F=K_r$.

A side of $\alpha$ is recurrent if the orbit visits it infinitely often. The first nonzero term of $T(x)-\alpha$ determines the next side, so the eventual side period is $\kappa=1$ or $2$.

\subsection{Relation to earlier work}

Meiburg \cite[Supplementary Section~O.6, Theorem~18 and pp.~74--75]{meiburg} uses rank-selected real roots in arithmetic circuits. The exact-witness obstruction there embeds successive kernels in products of symmetric groups and bounds prime divisors. Here a finite auxiliary field accounts for hidden states. After removing its effect, retaining the isomorphism types of simple factors gives sharp bounds even at composite degrees such as six. Real towers of degrees two and three and the reduction of quartics to such towers occur in conic constructions \cite[Section~2, pp.~104--105]{robertson}. For the related problem of repeated real radicals and subgroup chains see Isaacs and Moulton \cite{isaacs}. Lucero \cite{lucero} gives two sufficient conditions for multi-fold origami constructions. For angle division the bound involves the largest prime factor of the number of equal parts. For regular polygons it involves the largest prime factor of Euler's totient of the number of sides. In Theorem~\ref{solvable} the relevant integers are the orders of successive Galois groups, and the resulting bound is optimal.

Our dynamical criterion adapts \cite[Theorem~8.5]{radicals} to bounded degrees. Sections~\ref{sec:bounds} and~\ref{sec:solvable} determine the degree spectrum and give an exact formula in the eventually solvable case.

\section{Ordered towers and descent}

Inside a fixed real closed overfield let $C_b(B)$ be the union of towers starting at $B$ whose successive field degrees are at most $b$. The union is a field. Two towers can be concatenated after base change, since the degree of a primitive generator cannot increase. A finite subset of the union is therefore contained in one tower. All fields have characteristic zero.

\begin{lemma}\label{descent}
Let $E\subseteq U\subseteq V$ be fields of characteristic zero with $[V:U]\le b$. Write $\operatorname{ac}_E(W)$ for the elements of $W$ algebraic over $E$. Then
\[
[\operatorname{ac}_E(V):\operatorname{ac}_E(U)]\le [V:U].
\]
\end{lemma}

\begin{proof}
Put $C=\operatorname{ac}_E(U)$. For any finite extension $D/C$ in $\operatorname{ac}_E(V)$, a primitive element's minimal polynomial remains irreducible over $U$. Indeed the coefficients of a monic factor in $U$ are algebraic over $C$ and hence in $C$. Thus $[D:C]=[UD:U]\le[V:U]$. Every finite subset generates such a $D$, proving the bound.
\end{proof}

Only an upper bound on the descended degree is needed here. Preserving the form of a radical step requires the separate argument of \cite[Lemma~8.4]{radicals}.

\begin{lemma}\label{specialization}
Let $R$ be the field of convergent real Puiseux germs in the positive distance from $\alpha$ on one side, ordered by eventual sign. Let $B\subseteq R$ be finitely generated over $\mathbb A$ and take all towers inside $R$. Then a finite calculation in $C_b(B)$ can be implemented by fixed real-root ranks and rational operations on generators of $B$. Its specialization is valid sufficiently close to the endpoint on that side.
\end{lemma}

\begin{proof}
Use a primitive generator at each step and order its distinct real conjugates in the real closure. The convergent real Puiseux field is real closed by Newton--Puiseux as used in \cite[Section~8]{radicals}. All roots split in its complexification. The nonzero imaginary parts, differences between distinct real roots, leading coefficients and denominators have constant nonzero sign where real, or stay nonzero where complex, sufficiently near the endpoint. Thus no nonreal root becomes real there, and the chosen rank is constant. Specialize the finite list simultaneously.
\end{proof}

\section{A one-period criterion}

On a recurrent side, substitution by $T^{\circ\kappa}$ defines an ordered embedding $\sigma^\kappa:R\to R$. Indeed the new distance is a positive analytic germ of positive vanishing order, so its positive fractional powers are convergent Puiseux germs. A single iterate can switch sides. All occurrences of $C_b$ below use the indicated real closed ambient field.

\begin{theorem}\label{period}
For any stabilized $r\ge1$ as above, $\rho\le b$ if and only if on some recurrent side there exists a finite extension $B/F$ inside its convergent real Puiseux field $R$ with
\[
\sigma^\kappa(B)\subseteq C_b(B).
\]
\end{theorem}

\begin{proof}
For sufficiency choose a finite generating tuple for $B/\mathbb A$ and expressions for its shifted tuple. The outputs $X_0,\ldots,X_{\kappa-1}$ belong to $F$. By Lemma~\ref{specialization} all computations specialize on one late side. At an algebraic point of the orbit the generators have algebraic values, by their equations over $F$ with nonvanishing leading coefficients. Store the tuple at block starts. Hold it for the first $\kappa-1$ ticks and replace it on the last tick. A cyclic list of indicator coordinates selects the output and the update by polynomial combinations. All block calculations are valid on the held tuple.

For necessity we explain the adaptation of the recurrence argument of \cite[Theorem~8.5]{radicals}. The generic tuples and the return to a repeated order are as in that proof. Lemma~\ref{descent} replaces radical descent. For necessity we only need the selected values to solve their defining equations.

Form $Y_j=(s_j,x_j,\ldots,x_{j+r})$ from a realization, after aligning the offsets. The Zariski closures over $\mathbb A$ of successive tails stabilize. Choose a component of maximum dimension $\delta$. Points on that component in each tail are Zariski dense there by irreducibility. Since $\mathbb A$ is countable, choose increasing times avoiding successively every proper closed subset of the component. Pass to a diagonal subsequence on which all polynomial signs in all fixed integer offsets of the tuples and the finite calculations stabilize. Include the signs of $x_{j+\mu}-\alpha$ separately. The resulting ordered domain modulo eventual equality has an ordered fraction field. Work in its real closure.

For $\mu\le0$ put $U_\mu=\mathbb A(Y^{(\mu)})$ for the corresponding limiting tuple in this field. Every later tuple is algebraic over the preceding one, since all outputs and updates are computed by algebraic steps. Hence
\[
\delta=\operatorname{trdeg}_{\mathbb A} U_0
\le\operatorname{trdeg}_{\mathbb A} U_\mu\le\delta.
\]
Each tuple is generic on a maximum-dimensional component. The observation coordinates identify a copy $F_\mu$ of $F$ by the analytic identity theorem, with order determined by the side. Its relative algebraic closure $A_\mu$ in $U_\mu$ is finite over $F_\mu$. Indeed for a transcendence basis $\mathbf w$ of $U_\mu/F_\mu$ the degree is at most $[U_\mu:F_\mu(\mathbf w)]$ by linear disjointness of algebraic and purely transcendental extensions.

The component determines the pair $F_\mu\subset A_\mu$ up to coordinate identification. A finite extension has finitely many orders over a fixed base order, by embedding into its real closure. Thus two offsets $\mu<\nu\le0$ have identical component, side and order on this algebraic part. Let $k=\nu-\mu$. Since the sides at the two offsets agree, $k=h\kappa$ for some integer $h\ge1$. Thus $\sigma^k$ is an ordered embedding of the Puiseux field $R$ on that side. Compute the later tuple from the earlier one. Each selection adjoins a root of degree at most $b$. A nonzero leading coefficient on the subsequence is secured by the simultaneous sign choice, taking the actual degree there. Every later observation is algebraic over $F_\mu$, and so is $A_\nu$. Successive applications of Lemma~\ref{descent} put $A_\nu$ in $C_b(A_\mu)$.

For every polynomial over $\mathbb A$ in $X_0,\ldots,X_{r+k}$, its sign as a germ on the common side agrees with its eventual sign at the earlier offset, including the case of an identically zero germ. Thus the ordered identification of $F_\mu$ with $F$ extends to the full observation field through offset $\nu$, sending the observations to their actual germs. Extend to the relative real closures inside the ambient real closed fields. Write $B_0\subset R$ for the image of $A_\mu$. The coordinate isomorphism $A_\mu\to A_\nu$ now agrees on $F$ with substitution by $T^{\circ k}$. Both maps preserve order, so they agree on $B_0$ by uniqueness of ordered embeddings of algebraic extensions into a real closed field over the given base embedding. The descended tower is algebraic over $F_\mu$ and hence transfers as well. We obtain $\sigma^k(B_0)\subseteq C_b(B_0)$.

Form $B$ by adjoining to $B_0$ its shifts by $j\kappa$ for $1\le j<h$. These are algebraic of finite degree over their shifted bases, which lie in finite observation extensions of $F$. All but the last factor shift into $B$, and the last shifts into $C_b(B_0)\subseteq C_b(B)$. This proves necessity.
\end{proof}

\begin{remark}
The truth of the criterion is independent of the stabilized index $r$, since for every such index it is equivalent to $\rho\le b$.
\end{remark}

\begin{corollary}[{restricted radicals}]\label{restricted}
For a set of primes $\Pi$, write $\operatorname{Rad}^{\mathbb R}_\Pi(B)$ for the union in $R$ of finite towers adjoining real $p$th roots with $p\in\Pi$. A realization using field operations and these radicals exists exactly when on some recurrent side a finite extension $B/F$ in $R$ satisfies
\[
\sigma^\kappa(B)\subseteq\operatorname{Rad}^{\mathbb R}_\Pi(B).
\]
Square roots use the nonnegative branch on nonnegative inputs. Composite orders with all prime factors in $\Pi$ reduce to successive prime orders. The empty set gives rational realization.
\end{corollary}

\begin{proof}
By \cite[Lemma~8.4 and its proof]{radicals}, a real prime radical step descends trivially or as a radical of the same prime order. Thus the necessity argument introduces no new primes. Conversely the finitely many radicands specialize with their eventual signs, including identically zero radicands. The block construction applies unchanged.
\end{proof}

\begin{proposition}\label{finite}
For an orbit as in Section~\ref{sec:model}, without assuming $m<\infty$, $\rho<\infty$ if and only if $m<\infty$. In that case $\rho\le d$.
\end{proposition}

\begin{proof}
Necessity follows from semialgebraicity and \cite[Theorem~2.1]{dimension}. Conversely take $B=F$ in Theorem~\ref{period}. Its shift lies in $K_{r+\kappa}$, reached in $\kappa$ steps of degree $d$.
\end{proof}

\section{Lower bounds and strictness}\label{sec:bounds}

Fix a recurrent side with Puiseux field $R$. Work in the algebraic closure $R(i)$ of $R$. Let $L_n$ be the normal closure of $K_{r+n}/F$ there and put $G_n=\operatorname{Gal}(L_{n+1}/L_n)$. The abstract tower of normal closures is independent of the side up to compatible $F$-isomorphisms, since the observation fields are fields of analytic germs and their embeddings extend to algebraic closures. In Lemma~\ref{sections} we use the side carrying the witness $B$. A section of a group is a quotient of a subgroup. Let $\mathcal S_b$ consist of finite groups whose composition factors are isomorphic to sections of $S_b$.

\begin{lemma}\label{sections}
If $\rho\le b$, then $G_n\in\mathcal S_b$ eventually. In particular every prime divisor of $|G_n|$ is then at most $b$.
\end{lemma}

\begin{proof}
The class is closed under quotients, finite products and extensions by composition series. For a subgroup intersect a composition series with it and refine the intersections. The resulting simple factors are sections of the original factors, and a section of a section is a section.

Take the witness $B$ of Theorem~\ref{period} and its normal closure $B^*/F$. We have $C_b(C_b(B))=C_b(B)$ since a finite tower uses only finitely many coefficients from its base. Applying the injective substitution to a tower preserves its degrees, so $\sigma^\kappa(C_b(B))\subseteq C_b(B)$. The observations in the first block lie in $B$. Thus every finite observation window lies in a single bounded-step tower over $B$.

Starting with $B^*$, at each step adjoin all roots of all $F$-conjugates of the step's minimal polynomial. The resulting fields are normal over $F$, and each new kernel embeds in a product of symmetric groups of degrees at most $b$, as in \cite[Supplementary Section~O.6, pp.~74--75]{meiburg}. Taking a window through $r+n$ and restricting shows that $\operatorname{Gal}(B^*L_n/B^*)$ belongs to $\mathcal S_b$. The increasing fields $B^*\cap L_n$ stabilize since $B^*/F$ is finite. Hence for large $n$ the restriction image
\[
\operatorname{Gal}(L_{n+1}/(B^*\cap L_{n+1}))
\]
contains $G_n$, proving the assertion.
\end{proof}

\begin{theorem}\label{spectrum}
The finite values of $\rho$ are exactly $1,2,3,5,6,7,\ldots$. Each occurs with $T(x)-\alpha$ vanishing to order two at $\alpha$, and with a single state coordinate attaining both the minimum semialgebraic dimension and the optimal degree bound.
\end{theorem}

\begin{proof}
First eliminate four. Translate and normalize a quartic over an ordered field to $z^4+a_2z^2+a_1z+a_0$. For $a_1=0$ solve for $z^2$ and then $z$. Otherwise
\[
u(a_2+u)^2-4a_0u-a_1^2=0
\]
has a positive root in a real closure since the left side is negative at zero and eventually positive. With $v=\sqrt u$ the quartic factors as
\[
\left(z^2+vz+\frac{a_2+u-a_1/v}{2}\right)
\left(z^2-vz+\frac{a_2+u+a_1/v}{2}\right).
\]
Every specified real root therefore lies in a tower of degrees at most three. Applying this at each step gives $C_4(B)=C_3(B)$, so Theorem~\ref{period} excludes four.

For every integer $\ell\ge2$ put $P(y)=y^\ell-y$ and let $H$ be the analytic inverse branch at $P(1)=0$ with $H(0)=1$. Start at a small positive rational $t$, update $t$ to $t^2$, and output $H(t)$, the largest real root of $P(y)=t$. Indeed $P$ increases on $[1,\infty)$. These outputs are algebraic and
\[
T(x)=H(P(x)^2),\qquad T(1+e)=1+(\ell-1)e^2+O(e^3).
\]
A zero-dimensional state cannot yield this infinite sequence of distinct values. For $\ell=4$ the same state suffices with bound three. Let $u$ be the unique real root of $u^3+4tu-1=0$. For $t>0$ the cubic is strictly increasing and $0<u<1$. Substitution in the factorization above gives the positive root of the second quadratic,
\[
H(t)=\frac12\left(\sqrt u+\sqrt{\frac{2}{\sqrt u}-u}\right).
\]
Indeed that quadratic has negative constant term, and $y^4-y-t$ has exactly one positive root.

We extend the branching argument of \cite[Lemma~6.3]{radicals} to all $\ell\ge2$. The quartic and quintic already occur in \cite[Proposition~6.5]{radicals}, where the quintic rules out complex radicals. Over $\mathbb C(t)$ the polynomial cover is connected. Its critical points satisfy $y^{\ell-1}=1/\ell$ and are simple, with distinct critical values $-(\ell-1)y/\ell$ of common modulus
\[
\theta_\ell=(\ell-1)\ell^{-\ell/(\ell-1)}<1.
\]
Finite branch loops give transpositions generating the monodromy group, since the loop at infinity is inverse to their product. Transitivity makes their edge graph connected, so the group is $S_\ell$. This is the Morse polynomial case of \cite[Theorem~4.4.5]{serre}. The power cover of degree $2^j$ ramifies only at zero and infinity. Its intersection with the splitting field kills every finite inertia generator and is trivial. Thus the splitting field $M_j$ of $P(y)=t^{2^j}$ still has group $S_\ell$. Its finite branch points have modulus $\theta_\ell^{1/2^j}$, distinct for different $j$. Its intersection with the compositum of earlier fields is unramified at every finite point and hence trivial, since the projective line admits no nontrivial connected cover branched only at infinity in characteristic zero (Riemann--Hurwitz).

Now $t=P(X_0)$ and $X_j=H(t^{2^j})$. For $j=r+n+1$, the compositum of $M_0,\ldots,M_{j-1}$ contains $L_n$ after placing all fields in a common algebraic closure over $\mathbb C(t)$. Even over this compositum the next polynomial has group $S_\ell$, so over $L_n$ it has the same group and is irreducible. Its coefficients lie in $F$, so adjoining its splitting field to $L_n$ gives exactly $L_{n+1}$. Consequently $d=\ell$ and $G_n\simeq S_\ell$.

For $\ell\ge5$ the simple factor $A_\ell$ has order $\ell!/2>(\ell-1)!$, excluding bound $\ell-1$ by Lemma~\ref{sections}. For $\ell=3,4$ the prime divisor three excludes bound two, and for $\ell=2$ the nontrivial group excludes bound one. Thus $\ell=4$ gives $d=4$ and $\rho=3$. Finally the squaring map with identity output, started at a rational $t\in(0,1)$, gives $\rho=1$.
\end{proof}

\section{The eventually solvable case}\label{sec:solvable}

Write $q(G)$ for the largest prime divisor of $|G|$, setting $q(1)=1$.

\begin{lemma}[{consequences of \cite[Proposition~3.1]{radicals}}]\label{shift}
Let $\Omega$ be the algebraic closure of $F$ inside $R(i)$. For $a,n\ge0$, every extension of $\sigma^a$ from the observation fields to an embedding of $\Omega$ into itself satisfies $\sigma^a(L_n)\subseteq L_{n+a}$. Moreover $G_{n+1}\hookrightarrow G_n^d$. Hence $q(G_{n+1})\le q(G_n)$, and solvability persists once attained.
\end{lemma}

\begin{proof}
The one-step inclusion and the embedding are \cite[Proposition~3.1]{radicals}. Iterate one extension of $\sigma$ to obtain the inclusion for its $a$th power. Any other extension of $\sigma^a$ agrees with this power on $K_{r+n}$, so both images of $L_n$ are the splitting field of the same shifted minimal polynomial of a primitive element over $\sigma^a F$. The remaining assertions follow by passing to subgroups of direct powers.
\end{proof}

By \cite[Proposition~3.1 and Section~4]{radicals}, the sets of prime divisors of $|G_n|$ decrease to a stable set $\mathcal P_\infty$. When complex radical realization is possible, this is the least permissible set of radical primes by \cite[Theorem~4.1]{radicals}. Indeed, a set of primes is permissible exactly when it contains the prime divisors of some solvable $G_n$, and one can take $n$ beyond stabilization. For real square roots, \cite[Theorems~4.1 and~8.2]{radicals} give the group criterion and its one-period formulation. The next result shows that the largest prime in $\mathcal P_\infty$ suffices as a degree bound inside the real field whenever some $G_n$ is solvable. This includes the three-real-root cubic of \cite[Proposition~6.5]{radicals}, for which real radicals fail.

\begin{theorem}\label{solvable}
Suppose $m<\infty$ and $G_n$ is solvable for some $n\ge0$. Then
\[
\rho=\lim_{n\to\infty} q(G_n)=\max(\{1\}\cup\mathcal P_\infty).
\]
\end{theorem}

\begin{proof}
Lemma~\ref{shift} gives eventual constancy, say with value $q$. Lemma~\ref{sections} gives $\rho\ge q$. Choose $N$ beyond stabilization and the onset of solvability. Set $B=L_N\cap R$. Extend the ordered substitution $\sigma^\kappa$ on $R$ to $R(i)$ by fixing $i$. It maps $\Omega$ into itself because $\sigma^\kappa(F)\subseteq K_{r+\kappa}\subseteq\Omega$ and the image of every element algebraic over $F$ is algebraic over $\sigma^\kappa(F)$. Lemma~\ref{shift} applied to this restriction gives
\[
\sigma^\kappa(B)\subseteq L_{N+\kappa}\cap R.
\]
If $q=1$ the right side equals $B$. Otherwise set $L'=L_{N+\kappa}$, $Q=\operatorname{Gal}(L'/L_N)$ and let $c$ be complex conjugation on $L'$. The successive kernels exhibit $Q$ as solvable with all prime divisors at most $q$. Normality over $F\subseteq R$ makes both $L_N$ and $L'$ stable under $c$. Since $B$ is the fixed field of $c|_{L_N}$ in $L_N$, restriction to $L_N$ gives
\[
\operatorname{Gal}(L'/B)=Q\langle c\rangle,\qquad {L'}^{\langle c\rangle}=L'\cap R.
\]
Choose a series from $Q$ to $1$ normal in $Q\langle c\rangle$ with elementary abelian factors, by taking successive minimal normal subgroups inside the image of $Q$ in each quotient. Such a subgroup is solvable, hence abelian by minimality, and its subgroup killed by a suitable prime is characteristic and nontrivial. On each factor over $\mathbb F_p$, conjugation by $c$ admits an invariant complete flag because its minimal polynomial divides the split polynomial $X^2-1$, even in characteristic two. Lift the flags to obtain nested $c$-stable subgroups $W\supset W'$ of successive index $p\le q$. Then
\[
[W\langle c\rangle:W'\langle c\rangle]\le [W:W']=p.
\]
The fixed fields form a tower inside $R$ from $B$ to $L'\cap R$ with degrees at most $q$. Theorem~\ref{period} now gives $\rho\le q$.
\end{proof}

\begin{corollary}\label{small}
We have $\rho\le2$ exactly when some $G_n$ is a $2$-group. The conditions $\rho\le3$ and $\rho\le4$ are equivalent, and hold exactly when some $G_n$ has order with no prime divisor greater than three. If $\rho$ is composite, every $G_n$ is nonsolvable.
\end{corollary}

\begin{proof}
Necessity for both degree tests follows from Lemma~\ref{sections}. Conversely, groups of order $2^a3^b$ are solvable by Burnside's theorem. Apply Lemma~\ref{shift} and Theorem~\ref{solvable}. The same theorem gives the last assertion since its formula yields only one or a prime. The first test recovers \cite[Theorem~4.1]{radicals}, as the quadratic formula and the nonnegative square-root operation give the same tower closure.
\end{proof}

\begin{example}\label{cyclic}
For a prime $p$ observe $x=(1+t)^{1/p}$ under $t\mapsto t^2$ from a small positive rational. Here $t=x^p-1$. The polynomials $1+t^{2^j}$ are squarefree and pairwise coprime, so their classes are independent modulo $p$th powers over $\mathbb C(t)$ by valuations at their zeros. By Kummer theory the successive degrees remain $p$ even after adjoining all earlier roots and complex constants. Each step has degree at most $p$ before this base change, so equality holds both before and after it. For odd $p$, the first normal closure $L_1$ contains the $p$th roots of unity by taking ratios of roots. For $p=2$ they already lie in $F$. For $n\ge1$, $L_n$ lies in the compositum of $\mathbb C(t)$ with the roots through index $r+n$, since each defining binomial has coefficients in $F$. Adjoining the next root to $L_n$ therefore has degree $p$ and supplies every conjugate. Thus $G_n\simeq C_p$ for $n\ge1$ and $\rho=p$. For $p=5$, the group $C_5$ has order less than $3!$ but cannot be a section of $S_3$ since five does not divide six.
\end{example}

\begin{proposition}\label{necessary}
Let $p$ be prime and $\Pi$ a set of primes. The orbit of Example~\ref{cyclic} has a realization by field operations and real radicals of orders in $\Pi$ if and only if $p\in\Pi$.
\end{proposition}

\begin{proof}
If $p\in\Pi$, store $t$, update it by squaring and output $(1+t)^{1/p}$. For necessity, iterating a witness from Corollary~\ref{restricted} puts arbitrarily long windows in real $\Pi$-towers over $B$. Pass to $E=B^*(i)$, where $B^*$ is the normal closure of $B/F$. The finite normal extension $E/F$ contains all roots of unity since $\mathbb A(i)\subseteq E$. For each step of prime order $s\in\Pi$, adjoining all conjugate radicals gives a kernel embedding in a product of cyclic groups of order $s$, since each radical can only be multiplied by an $s$th root of unity. Thus $\operatorname{Gal}(EL_n/E)$ has no prime divisor outside $\Pi$. Once $E\cap L_n$ stabilizes, the restriction argument of Lemma~\ref{sections} gives the same conclusion for $G_n\simeq C_p$. Hence $p\in\Pi$, including when $p=2$.
\end{proof}

\section{Further questions}

For nonsolvable successive groups, can one determine $\rho$ from the groups and the real order without quantifying over $B$? Lemma~\ref{sections} retains the isomorphism types of simple factors but ignores the action of conjugation used in Theorem~\ref{solvable}. Can one bound $[B:F]$ in terms of a defining correspondence and the chosen root ranks? The recurrence proof supplies neither an effective search nor a uniform degree bound.

\section*{AI disclosure}

ChatGPT (GPT-6.3 Astra) was used throughout the initial research, development and verification of proofs, literature review, drafting and revision. Work in Codex with the same model included checking the ordered tower argument and the solvable case, verifying the examples, checking references, and preparing the LaTeX source and PDF. Claude~Opus~5.6 provided AI review of successive drafts, checked the manuscript's formatting, identified related literature, and proposed the refinement using simple sections in Lemma~\ref{sections} and the formula and proof in Theorem~\ref{solvable}.


\begin{thebibliography}{9}

\bibitem{dimension}
E. Kato, \emph{Local Convergence and Minimal Semialgebraic Realizations of Analytic Orbits}, \href{https://hexagonmath.org/2701.00740}{Hexagon 2701.00740} (2027).

\bibitem{radicals}
E. Kato, \emph{Rational and Radical Realizations of Analytic Orbits via Towers of Normal Closures}, \href{https://hexagonmath.org/2701.00783}{Hexagon 2701.00783} (2027).

\bibitem{meiburg}
A. Meiburg, \emph{$\exists\mathbb R\subseteq\mathsf{CH}$}, \href{https://arxiv.org/abs/2610.10514v1}{arXiv:2610.10514v1} (2026).

\bibitem{robertson}
J. Robertson and C. Snyder, \emph{A simple geometric construction involving ultraradicals}, J. Aust. Math. Soc. \textbf{91} (2011), 103--124. \href{https://doi.org/10.1017/S1446788711001443}{DOI}.

\bibitem{isaacs}
I. M. Isaacs and D. P. Moulton, \emph{Real fields and repeated radical extensions}, J. Algebra \textbf{201} (1998), no. 2, 429--455. \href{https://doi.org/10.1006/jabr.1997.7307}{DOI}. \href{https://arxiv.org/abs/math/9702232}{Preprint}.

\bibitem{serre}
J.-P. Serre, \emph{Topics in Galois Theory}, second edition, notes written by H. Darmon, Research Notes in Mathematics \textbf{1}, A K Peters, 2008.

\bibitem{lucero}
J. C. Lucero, \emph{Division of an angle into equal parts and construction of regular polygons by multi-fold origami}, Forum Geom. \textbf{19} (2019), 45--52. \href{https://arxiv.org/abs/1902.01649}{arXiv:1902.01649}.
\end{thebibliography}
\end{document}